\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\ip}[2]{\langle #1, #2 \rangle}
\newcommand{\op}{\mathrm{op}}

\newcommand{\rank}{\operatorname{rank}}

\title{Obstructions to Generalized-Rectangle and Slice Covers of Multiparty Cylinder Intersections}
\author{Kyle Cain}
\date{\today}

\begin{document}

\maketitle

\begin{abstract}
In recent work on three-party Number-on-Forehead (NOF) communication complexity, Kelley and Lyu (FOCS 2025) proved a structural covering lemma showing that every sparse three-party cylinder intersection $F(x_1,x_2,x_3)$ of density $2^{-d}$ can be pointwise covered by a sum of slice functions---combinatorial rectangles across a $1$-vs-$2$ bipartition of the coordinates---with total density $2^{-\Omega(d^{1/2})}$. They asked whether an analogous covering theorem holds for $k \ge 4$ parties using either slice functions ($1$-vs-$(k-1)$) or more general ``generalized rectangles'' $g(x_S) h(x_T)$ across arbitrary bipartitions $[k] = S \sqcup T$.

We resolve the balanced generalized-rectangle question negatively for all $k \ge 4$, and establish a Behrend-type barrier for arbitrary generalized-rectangle and slice covers combined. At $k = 4$, for every prime $p \ge 5$, constant $C \ge 1$, and integer $m \ge 2C + 7$, we construct an explicit four-party cylinder intersection $F \colon (\F_p^m)^4 \to \{0,1\}$ of density $\E[F] = 2^{-d}$ (with $2\log_2 p < d < 3\log_2 p$) from the simplicial coboundary of the standard inner product on $\F_p^m$ restricted to a Behrend-type progression-free set $B \subseteq \F_p$. Using a Parseval-sharpened spectral estimate across all three balanced cuts, we prove that:
\begin{enumerate}
    \item Every fractional cover of $F$ by balanced ($2$-vs-$2$) generalized rectangles of density at least $p^{-2C}$ (freely mixing all three balanced cuts) has total density at least $1 - 3p^{-3/2}$; moreover, any integral cover by arbitrary balanced generalized rectangles of total density at most $1/2$ requires $\Omega(|\Omega|^{1/4} 2^{-\frac{3}{2}d})$ rectangles.
    \item Every fractional cover of $F$ allowing all $1$-vs-$3$ slice functions and $2$-vs-$2$ generalized rectangles simultaneously (each of density at least $p^{-2C}$) has total density at least $\frac{|B|}{p}(1 - 3p^{-3/2}) = 2^{-O(\sqrt{d})}$---ruling out cover density $2^{-\omega(\sqrt{d})}$ (matching the Kelley--Lyu exponent) and tight up to a $1 + O(p^{-3/2})$ factor. The analogous unrestricted integral cover bound requires $\Omega(|\Omega|^{1/4} 2^{-2d})$ pieces whenever the total density is at most $\frac{|B|}{2p}$, and any cover $F \le \sum_{a=1}^4 \psi_a(x_{-a})$ by four unrestricted nonnegative cylinders has total expectation at least $\frac{|B|}{p}(1 - O(p^{-3/2})) = 2^{-O(\sqrt{d})}$.
\end{enumerate}
Finally, we generalize the construction to every fixed $k \ge 4$ without dummy coordinates, refuting generalized-rectangle covers across all bipartitions with $\min(|S|, |T|) \ge 2$ and establishing the $2^{-O_k(\sqrt{d})}$ Behrend barrier for arbitrary slice and generalized-rectangle covers combined.
\end{abstract}

\section{Introduction}
\label{sec:intro}

In the $k$-party Number-on-Forehead (NOF) communication model introduced by Chandra, Furst, and Lipton~\cite{ChandraFurstLipton1983}, $k$ players hold inputs $(x_1, \dots, x_k) \in X_1 \times \dots \times X_k$, where player $j$ sees every coordinate except $x_j$. A deterministic protocol of cost $c$ partitions the product space $\Omega = X_1 \times \dots \times X_k$ into at most $2^c$ \emph{cylinder intersections}---functions of the form
\[
    F(x_1, \dots, x_k) = \prod_{j=1}^k \phi_j(x_{-j}),
\]
where $x_{-j} = (x_1, \dots, x_{j-1}, x_{j+1}, \dots, x_k)$ and each $\phi_j \colon \prod_{i \neq j} X_i \to \{0,1\}$ is a cylinder. Proving lower bounds for explicit functions in the NOF model reduces to showing that no large cylinder intersection is monochromatic (or correlates strongly with the target function)~\cite{BabaiNisanSzegedy1992}.

A recent breakthrough of Kelley, Lovett, and Meka~\cite{KelleyLovettMeka2024}, building on the analytic methods of Kelley and Meka~\cite{KelleyMeka2023} for $3$-term arithmetic progressions, gave the first explicit separation of $\Omega(\log^{1/3} N)$ versus $O(1)$ between deterministic and randomized $3$-party NOF communication complexity. Kelley and Lyu~\cite{KelleyLyu2025} subsequently sharpened this separation to $\Omega(\log^{1/2} N)$ by developing a more efficient sifting argument for bipartite grid norms and proving a structural covering result for $3$-party cylinder intersections, which they termed a \emph{Slice Function Removal Lemma}~\cite[Theorem~1.2]{KelleyLyu2025}.

In the $3$-party setting, a \emph{slice function} on $X_1 \times X_2 \times X_3$ is a $\{0,1\}$-valued combinatorial rectangle across one of the three $1$-vs-$2$ bipartitions, i.e., a function of the form $g(x_1) h(x_2, x_3)$, $g(x_2) h(x_1, x_3)$, or $g(x_3) h(x_1, x_2)$. Kelley and Lyu showed that any $3$-party cylinder intersection $F \colon X_1 \times X_2 \times X_3 \to \{0,1\}$ of density $\E[F] \le 2^{-d}$ can be pointwise covered by a sum of at most $2^{O(d)} \log |\Omega|$ slice functions whose total expectation is at most $2^{-\Omega(d^{1/2})}$. At the core of their proof is a fractional covering theorem (obtained via linear programming duality) for large slice functions of density at least $2^{-O(d)}$.

At the end of Section~1 of~\cite{KelleyLyu2025}, Kelley and Lyu asked whether their covering theorem extends to $k$-party cylinder intersections $F(x_1, \dots, x_k)$ over $X_1 \times \dots \times X_k$ for $k \ge 4$, using either slice functions ($1$-vs-$(k-1)$) or more general \emph{generalized rectangles}---functions of the form $g(x_S) h(x_T)$ across a nontrivial bipartition $[k] = S \sqcup T$. Moreover, in Footnote~11 of~\cite{KelleyLyu2025}, they explicitly noted that no obstruction (Behrend-type or otherwise) was known to substantially improving the cover density when covering cylinder intersections by slice functions. While recent work of Wang, Wang, and Wu~\cite{WangWangWu2026} achieved optimal $O_k(1)$ versus $\Omega_k(n)$ randomized-versus-nondeterministic NOF separations for every fixed $k \ge 3$ via algebraic geometry codes---bypassing slice covers entirely---understanding the combinatorial covering structure of $k \ge 4$ cylinder intersections remains open (see also~\cite{JaberLiuLovettOstuniSawhney2025,Meka2026}).

At $k = 3$, every nontrivial bipartition of $[3]$ has sizes $1$ and $2$. At $k = 4$, however, nontrivial bipartitions split into two qualitatively different types:
\begin{itemize}
    \item \emph{unbalanced ($1$-vs-$3$) slices}, with $|S| = 1$ and $|T| = 3$; and
    \item \emph{balanced ($2$-vs-$2$) generalized rectangles}, with $|S| = |T| = 2$, corresponding to the three cuts $(12 \mid 34)$, $(13 \mid 24)$, and $(14 \mid 23)$.
\end{itemize}

\subsection{Main results}

In this paper we construct an explicit family of sparse $4$-party cylinder intersections over $(\F_p^m)^4$ that simultaneously rules out balanced ($2$-vs-$2$) generalized-rectangle covers altogether and establishes a Behrend-type $2^{-O(\sqrt{d})}$ lower bound when $1$-vs-$3$ slices and $2$-vs-$2$ generalized rectangles are combined.

Throughout, for a finite set $\Omega$ and a function $f \colon \Omega \to \R$, we write $\E[f] = \E_{x \sim \Omega}[f(x)]$ for the expectation under the uniform distribution on $\Omega$. For a nonempty set (or $\{0,1\}$-valued indicator) $F \colon \Omega \to \{0,1\}$, we write $\E_{x \sim F}[f(x)] = \E[F \cdot f] / \E[F]$ for the expectation conditioned on $F(x) = 1$.

\begin{definition}[Generalized rectangles and covers]
Let $\Omega = X_1 \times X_2 \times X_3 \times X_4$. A \emph{generalized rectangle} on $\Omega$ is a function $s \colon \Omega \to [0,1]$ of the form
\[
    s(x_1,x_2,x_3,x_4) = g(x_S)\, h(x_T)
\]
for some nontrivial bipartition $[4] = S \sqcup T$ ($1 \le |S| \le 3$) and functions $g \colon \prod_{a \in S} X_a \to [0,1]$ and $h \colon \prod_{b \in T} X_b \to [0,1]$. We call $s$ a \emph{balanced ($2$-vs-$2$) generalized rectangle} if $|S| = |T| = 2$, and a \emph{($1$-vs-$3$) slice function} if $|S| = 1$ or $|T| = 1$.

A \emph{fractional cover} of $F \colon \Omega \to \{0,1\}$ is an inequality $F(x) \le \sum_{i=1}^R c_i s_i(x)$ holding for all $x \in \Omega$, with coefficients $c_i \ge 0$; its \emph{total weight} (or \emph{cover density}) is $\sum_{i=1}^R c_i \E[s_i]$. An \emph{integral cover} is a fractional cover in which every $c_i = 1$ and every $s_i$ is $\{0,1\}$-valued.
\end{definition}

Note that allowing $[0,1]$-valued factors $g, h$ only strengthens our lower bounds, which in particular apply to standard $\{0,1\}$-valued combinatorial rectangles.

\begin{theorem}[Fractional cover obstruction at $k = 4$]
\label{thm:main-fractional}
Let $p \ge 5$ be a prime, $C \ge 1$ a real number, and $m \ge 2C + 7$ an integer. Set $N = p^m$ and $\Omega = (\F_p^m)^4$. There exists a subset $B \subseteq \F_p$ of size $|B| = p \cdot 2^{-O(\sqrt{\log_2 p})}$ (with $|B| \ge 2$ for all $p \ge 5$) and an explicit $4$-party cylinder intersection $F(x_1,x_2,x_3,x_4) = \prod_{j=1}^4 \phi_j(x_{-j}) \in \{0,1\}$ on $\Omega$ of density
\[
    \E[F] = \frac{|B|}{p^3}\bigl(1 \pm 3p^{-5/2}\bigr) =: 2^{-d},
    \qquad \text{with } 2\log_2 p < d < 3\log_2 p,
\]
such that for every fractional cover $F \le \sum_{i=1}^R c_i s_i$ by generalized rectangles $s_i$ each satisfying $\E[s_i] \ge p^{-2C}$ (in particular, whenever $\E[s_i] \ge 2^{-\frac{2}{3}Cd}$):
\begin{enumerate}
    \item[\textnormal{(a)}] \textbf{Complete failure of balanced covers.} If every $s_i$ is a balanced ($2$-vs-$2$) generalized rectangle (freely mixing all three cuts $(12 \mid 34)$, $(13 \mid 24)$, and $(14 \mid 23)$), then
    \[
        \sum_{i=1}^R c_i\, \E[s_i] \;\ge\; 1 - 3 p^{-3/2}.
    \]
    \item[\textnormal{(b)}] \textbf{Behrend barrier for arbitrary covers.} If the $s_i$ are arbitrary generalized rectangles (freely mixing all $1$-vs-$3$ slices and $2$-vs-$2$ generalized rectangles), then
    \[
        \sum_{i=1}^R c_i\, \E[s_i] \;\ge\; \frac{|B|}{p}\bigl(1 - 3 p^{-3/2}\bigr) \;=\; 2^{-O(\sqrt{d})}.
    \]
\end{enumerate}
Moreover, the single $1$-vs-$3$ slice $s(x) = \phi_1(x_2,x_3,x_4)$ covers $F$ with density $\E[s] = \frac{|B|}{p}(1 \pm p^{-5/2})$, so the lower bound in~\textnormal{(b)} is tight up to a $1 + O(p^{-3/2})$ factor.
\end{theorem}

\begin{remark}[Comparison with $k = 3$ and Footnote~11 of~\cite{KelleyLyu2025}]
\label{rem:k3}
In Footnote~11 of~\cite{KelleyLyu2025}, Kelley and Lyu observed that no Behrend-type (or other) obstruction was known for slice-function covers of cylinder intersections. Indeed, at $k = 3$, any additive identity $y_1(x_2,x_3) + y_2(x_1,x_3) = y_3(x_1,x_2)$ into an abelian group $G$ separates into $1$-variable functions: fixing $x_2 = x_2^{(0)}$ yields $y_2(x_1,x_3) = y_3(x_1,x_2^{(0)}) - y_1(x_2^{(0)},x_3) =: a(x_1) + c(x_3)$, and then fixing $x_3 = x_3^{(0)}$ yields $y_3(x_1,x_2) = a(x_1) + d(x_2)$ for $d(x_2) := y_1(x_2,x_3^{(0)}) + c(x_3^{(0)})$. Conditioning on $a(x_1) = t \in G$ therefore partitions the resulting Behrend cylinder intersection $F = \1[y_1 \in B]\,\1[y_2 \in B]\,\1[y_3 \in 2B]$ into $|G|$ disjoint $1$-vs-$2$ slices of total density $\E[F] = 2^{-d}$. For the concrete construction $x_1 - x_2 = x_2 - x_3 \in B$ over $\F_p$, each slice $s_c(x_1,x_2,x_3) = \1[x_1 = c]\,\1[2x_2 - x_3 = c,\, x_2 - x_3 \in B]$ has density $|B|/p^3 \ge 2^{-2d}$, so $R = p \le 2^d$ slices cover $F$ exactly with total density $|B|/p^2 = 2^{-d}$. At $k = 4$, by contrast, the simplicial $2$-coboundary of pairwise inner products $\ip{x_a}{x_b}$ on $\F_p^m$ supplies a linear identity among $3$-variable faces that does not separate into $1$-variable functions, keeping its fibers spectrally pseudorandom across every $1$-vs-$3$ and $2$-vs-$2$ bipartition. Moreover, because any cylinder intersection $F = \prod_{j=1}^4 \phi_j$ is trivially covered by any single cylinder $\phi_j$, achieving cover density $(1 - o(1))\min_j \E[\phi_j]$ while $\E[F] \approx p^{-2}\min_j \E[\phi_j]$ is the strongest possible obstruction relative to the individual cylinder densities. Theorem~\ref{thm:main-fractional} therefore gives both a complete refutation of balanced ($2$-vs-$2$) generalized-rectangle covers and the first Behrend-type $2^{-O(\sqrt{d})}$ obstruction to slice-function covers at $k = 4$.
\end{remark}

As an immediate consequence of the same spectral bounds, we also rule out small-size \emph{unrestricted} integral covers (with no lower bound on the density of individual rectangles), matching the formulation of~\cite[Theorem~1.2]{KelleyLyu2025}.

\begin{corollary}[Unrestricted integral cover obstruction]
\label{cor:main-integral}
Let $p \ge 5$ be a prime, $m \ge 7$ an integer, $N = p^m$, and let $F$ on $\Omega = (\F_p^m)^4$ be the $4$-party cylinder intersection of Section~\ref{sec:construction} with $\E[F] =: 2^{-d}$ ($2\log_2 p < d < 3\log_2 p$). Let $F \le \sum_{i=1}^R s_i$ be an integral cover of $F$ by generalized rectangles with no minimum-density restriction on the $s_i$.
\begin{enumerate}
    \item[\textnormal{(a)}] If every $s_i$ is a balanced ($2$-vs-$2$) generalized rectangle and $\sum_{i=1}^R \E[s_i] \le \frac{1}{2}$, then
    \[
        R \;\ge\; \frac{|B| N}{1800 p^4} \;=\; \Omega\bigl(|\Omega|^{1/4} 2^{-\frac{3}{2}d}\bigr).
    \]
    \item[\textnormal{(b)}] If the $s_i$ are arbitrary ($1$-vs-$3$ or $2$-vs-$2$) generalized rectangles and $\sum_{i=1}^R \E[s_i] \le \frac{|B|}{2p}$, then
    \[
        R \;\ge\; \frac{|B| N}{200 p^5} \;=\; \Omega\bigl(|\Omega|^{1/4} 2^{-2d}\bigr).
    \]
\end{enumerate}
\end{corollary}

In contrast, Kelley and Lyu's $3$-party theorem~\cite[Theorem~1.2]{KelleyLyu2025} produces an integral cover using only $2^{O(d)} \log |\Omega|$ slice functions. Corollary~\ref{cor:main-integral}(a) shows that for $4$-party cylinder intersections, any balanced generalized-rectangle cover achieving non-trivial total density $\le 1/2$ requires polynomially many rectangles in $|\Omega|$ rather than $\operatorname{polylog}(|\Omega|)$.

Finally, if one restricts to covering $F$ by a sum of four arbitrary nonnegative cylinders (with no $[0,1]$-boundedness or minimum-density assumption), the same spectral bound yields the Behrend barrier unconditionally.

\begin{corollary}[Unrestricted nonnegative cylinder covers]
\label{cor:cylinder-cover}
Let $p \ge 5$ be a prime, $m \ge 9$ an integer, and let $F$ on $\Omega = (\F_p^m)^4$ be the $4$-party cylinder intersection of Section~\ref{sec:construction} with $\E[F] =: 2^{-d}$. For any four nonnegative functions $\psi_1, \psi_2, \psi_3, \psi_4 \colon (\F_p^m)^3 \to \R_{\ge 0}$ satisfying $F(x_1,x_2,x_3,x_4) \le \sum_{a=1}^4 \psi_a(x_{-a})$ pointwise on $\Omega$,
\[
    \sum_{a=1}^4 \E[\psi_a] \;\ge\; \frac{|B|}{p}\bigl(1 - 3p^{-3/2}\bigr) \;=\; 2^{-O(\sqrt{d})}.
\]
\end{corollary}

\subsection{Overview of the construction and proof}

The construction combines two elementary ingredients:
\begin{enumerate}
    \item \textbf{Simplicial coboundary of inner products.} For $x_1,x_2,x_3,x_4 \in \F_p^m$, define the pairwise inner products $G_{ab}(x_a,x_b) = \ip{x_a}{x_b} \in \F_p$ for $1 \le a < b \le 4$. Taking the alternating sum around each of the four triangular faces of the complete graph $K_4$ produces four $3$-variable functions $y_1, y_2, y_3, y_4 \colon (\F_p^m)^3 \to \F_p$ satisfying the linear identity
    \[
        y_1(x_2,x_3,x_4) - y_2(x_1,x_3,x_4) + y_3(x_1,x_2,x_4) = y_4(x_1,x_2,x_3).
    \]
    \item \textbf{Behrend fiber isolation.} Choose a dense subset $B \subseteq \F_p$ of size $p \cdot 2^{-O(\sqrt{\log p})}$ with no nontrivial solutions to $b_1 + b_2 + b_3 \equiv 3b_4 \pmod p$ (Lemma~\ref{lem:behrend}). Defining $\phi_1 = \1[y_1 \in B]$, $\phi_2 = \1[-y_2 \in B]$, $\phi_3 = \1[y_3 \in B]$, and $\phi_4 = \1[y_4 \in 3B]$, the identity $y_1 + (-y_2) + y_3 = y_4$ forces every point in $F = \phi_1\phi_2\phi_3\phi_4$ to lie in a common fiber $y_1 = -y_2 = y_3 = b$ for a unique $b \in B$. (Note that refuting balanced $2$-vs-$2$ covers alone does not require a Behrend set---taking $B = \{0\}$ already yields total balanced weight $1 - o(1)$ by Lemma~\ref{lem:2v2-spectral}; the Behrend set $B$ is what upgrades the same $F$ to achieve the tight $2^{-O(\sqrt{d})}$ lower bound against $1$-vs-$3$ slices.)
\end{enumerate}

The proof of Theorem~\ref{thm:main-fractional} then proceeds by Fourier expansion and a direct spectral-norm estimate across each bipartition of $[4]$:
\begin{itemize}
    \item Across any balanced ($2$-vs-$2$) cut $(S \mid T)$, every nontrivial Fourier character $\psi_\alpha$ ($\alpha \in \F_p^3 \setminus \{0\}$) of the fiber indicator $F_b$ has a nonzero $2 \times 2$ cross-coefficient matrix between $x_S$ and $x_T$. By character orthogonality over $\F_p^m$, its Gram matrix has operator norm at most $N^3$, yielding $\|M_\alpha\|_{\op} \le N^{3/2}$ (Lemma~\ref{lem:2v2-spectral}). Summing over $\alpha$ and $b \in B$ shows that $F$ is spectrally pseudorandom against all balanced generalized rectangles, so $\E_{x \sim F}[r] \le (1 + O(p^{-3/2})) \E[r]$.
    \item Across any unbalanced ($1$-vs-$3$) cut $(a \mid [4]\setminus\{a\})$, conditioning on $z = x_{-a}$ lying in the face set $\mathcal{C}_a = \{z : \phi_a(z) = 1\}$ uniquely determines $b(z) \in B$, and membership in $F$ reduces to two $\F_p$-linear equations in $x_a$. Every nontrivial character in this two-equation expansion defines a surjective linear functional of $z$ into $\F_p^m$, giving operator norm at most $N^{3/2}$ (Lemma~\ref{lem:1v3-spectral}). Consequently, every $1$-vs-$3$ slice satisfies $\E_{x \sim F}[s] \le \frac{p}{|B|}(1 + O(p^{-3/2})) \E[s]$.
\end{itemize}
Averaging any fractional cover $F \le \sum c_i s_i$ over $x \sim F$ immediately yields both parts of Theorem~\ref{thm:main-fractional}, and splitting an integral cover at a density threshold ($\tau = 144p^4/(|B|N)$ for balanced cuts and $\tau = 16p^4/N$ for mixed cuts) yields Corollary~\ref{cor:main-integral}.

\section{Preliminaries and the Behrend Set}
\label{sec:prelim}

For a matrix $M \in \C^{U \times V}$, its operator norm is
\[
    \|M\|_{\op} = \sup_{\|u\|_2 = 1,\, \|v\|_2 = 1} |u^* M v| = \sqrt{\lambda_{\max}(M M^*)}.
\]
We use the following standard fact: if $D_1 \in \C^{U \times U}$ and $D_2 \in \C^{V \times V}$ are diagonal matrices with entries of modulus at most $1$, then $\|D_1 M D_2\|_{\op} \le \|M\|_{\op}$. Also, for any function $g \colon U \to [0,1]$ with $\mu_g = \frac{1}{|U|} \sum_{u \in U} g(u)$, we have
\[
    \|g\|_2^2 = \sum_{u \in U} g(u)^2 \le \sum_{u \in U} g(u) = |U|\, \mu_g,
    \qquad\text{so } \|g\|_2 \le \sqrt{|U|\, \mu_g}.
\]

We next record the Behrend-type construction~\cite{Behrend1946} adapted to the four-variable linear equation $b_1 + b_2 + b_3 \equiv 3b_4 \pmod p$. We include the short proof for completeness.

\begin{lemma}[Behrend set for $b_1 + b_2 + b_3 \equiv 3b_4 \pmod p$]
\label{lem:behrend}
For every prime $p \ge 5$, there exists a subset $B \subseteq \{0, 1, \dots, \lfloor (p-1)/3 \rfloor\} \subseteq \F_p$ such that:
\begin{enumerate}
    \item[\textnormal{(i)}] Whenever $b_1, b_2, b_3, b_4 \in B$ satisfy $b_1 + b_2 + b_3 \equiv 3b_4 \pmod p$, we have $b_1 = b_2 = b_3 = b_4$.
    \item[\textnormal{(ii)}] $|B| \ge 2$ for all $p \ge 5$, and $|B| \ge p \cdot 2^{-c\sqrt{\log_2 p}}$ for an absolute constant $c > 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $5 \le p < 81$, take $B = \{0, 1\}$. Then $|B| = 2$, $\max B = 1 \le (p-1)/3$, and since $0, 1, 2, 3$ are distinct modulo $p \ge 5$, the equation $b_1 + b_2 + b_3 \equiv 3b_4 \pmod p$ has only the trivial solutions $b_1 = b_2 = b_3 = b_4 \in \{0, 1\}$.

Now assume $p \ge 81$. Set $r = \lfloor \sqrt{\log_3 p} \rfloor \ge 2$ and $D = \lfloor \frac{1}{3} p^{1/r} \rfloor$. Since $\frac{\log_3 p}{r} \ge \sqrt{\log_3 p} \ge 2$, we have $p^{1/r} \ge 9$, so $D \ge 3$ and $(3D)^r \le p$. Define the base-$3D$ encoding $\iota \colon \{0, 1, \dots, D-1\}^r \to \Z$ by
\[
    \iota(v_0, \dots, v_{r-1}) = \sum_{i=0}^{r-1} v_i (3D)^i.
\]
Then $\iota$ is injective and every $v \in \{0, \dots, D-1\}^r$ satisfies
\[
    0 \le \iota(v) \le (D-1)\frac{(3D)^r - 1}{3D - 1} < \frac{(3D)^r}{3} \le \frac{p}{3},
\]
so $\iota(v) \in \{0, 1, \dots, \lfloor (p-1)/3 \rfloor\}$.

For each $v \in \{0, \dots, D-1\}^r$, the squared Euclidean norm $\|v\|_2^2 = \sum_{i=0}^{r-1} v_i^2$ is an integer in $\{0, 1, \dots, r(D-1)^2\}$, which has $r(D-1)^2 + 1 \le r D^2$ possible values (as $r \ge 2$ and $D \ge 3$). Choose $R$ maximizing the size of the sphere $S_R = \{v \in \{0, \dots, D-1\}^r : \|v\|_2^2 = R\}$. By the pigeonhole principle, $|S_R| \ge D^r / (r D^2) = D^{r-2}/r$; moreover, since $S_1$ contains the $r$ standard basis vectors $e_0, \dots, e_{r-1} \in \{0, \dots, D-1\}^r$, we have $|S_R| \ge r \ge 2$ for every $p \ge 81$.
Set $B = \iota(S_R) \pmod p$. Because $D \ge \frac{1}{3}p^{1/r} - 1 \ge \frac{1}{6}p^{1/r}$ (as $p^{1/r} \ge 9$), we obtain
\[
    |B| = |S_R| \ge \frac{(p^{1/r}/6)^{r-2}}{r} = \frac{p \cdot p^{-2/r}}{r \cdot 6^{r-2}} = p \cdot 2^{-O(\sqrt{\log_2 p})}.
\]
To verify~(i), let $b_j = \iota(v_j)$ with $v_j \in S_R$ ($j = 1,2,3,4$) satisfy $b_1 + b_2 + b_3 \equiv 3b_4 \pmod p$. Because $0 \le b_j \le (p-1)/3$, both $b_1 + b_2 + b_3$ and $3b_4$ lie in $\{0, 1, \dots, p-1\}$, so equality holds in $\Z$: $b_1 + b_2 + b_3 = 3b_4$. Since every digit of $v_j$ is at most $D-1$, we have $v_{1,i} + v_{2,i} + v_{3,i} \le 3D - 3 < 3D$ and $3v_{4,i} \le 3D - 3 < 3D$ for every $i$, so there are no carries in base $3D$. Uniqueness of base-$3D$ representation therefore gives $v_1 + v_2 + v_3 = 3v_4$ in $\Z^r$. Expanding the sum of squared pairwise differences yields
\[
    \|v_1 - v_2\|_2^2 + \|v_1 - v_3\|_2^2 + \|v_2 - v_3\|_2^2
    = 3\bigl(\|v_1\|_2^2 + \|v_2\|_2^2 + \|v_3\|_2^2\bigr) - \|v_1 + v_2 + v_3\|_2^2
    = 9R - \|3v_4\|_2^2 = 0.
\]
Hence $v_1 = v_2 = v_3$, and $3v_1 = 3v_4$ gives $v_1 = v_2 = v_3 = v_4$.
\end{proof}

\section{The Four-Party Cylinder Intersection}
\label{sec:construction}

Fix a prime $p \ge 5$, an integer $m \ge 1$, and set $N = p^m$ and $\Omega = (\F_p^m)^4$. Let $B \subseteq \F_p$ be the set from Lemma~\ref{lem:behrend}. For $x = (x_1, x_2, x_3, x_4) \in \Omega$, write
\[
    G_{ab}(x_a, x_b) = \ip{x_a}{x_b} = \sum_{\ell=1}^m x_{a,\ell} x_{b,\ell} \in \F_p
    \qquad (1 \le a < b \le 4),
\]
and define the four $3$-variable coboundary faces $y_j \colon (\F_p^m)^3 \to \F_p$ by
\begin{align*}
    y_1(x_2, x_3, x_4) &= G_{34}(x_3, x_4) - G_{24}(x_2, x_4) + G_{23}(x_2, x_3), \\
    y_2(x_1, x_3, x_4) &= G_{34}(x_3, x_4) - G_{14}(x_1, x_4) + G_{13}(x_1, x_3), \\
    y_3(x_1, x_2, x_4) &= G_{24}(x_2, x_4) - G_{14}(x_1, x_4) + G_{12}(x_1, x_2), \\
    y_4(x_1, x_2, x_3) &= G_{23}(x_2, x_3) - G_{13}(x_1, x_3) + G_{12}(x_1, x_2).
\end{align*}
Direct cancellation of the six terms $G_{ab}$ gives the simplicial coboundary identity
\begin{equation}
\label{eq:coboundary}
    y_1(x_2, x_3, x_4) - y_2(x_1, x_3, x_4) + y_3(x_1, x_2, x_4) = y_4(x_1, x_2, x_3)
\end{equation}
identically on $\Omega$. Define four cylinders $\phi_1, \phi_2, \phi_3, \phi_4 \colon \Omega \to \{0,1\}$ by
\[
    \phi_1(x_{-1}) = \1[y_1 \in B], \quad
    \phi_2(x_{-2}) = \1[-y_2 \in B], \quad
    \phi_3(x_{-3}) = \1[y_3 \in B], \quad
    \phi_4(x_{-4}) = \1[y_4 \in 3B],
\]
where $3B = \{3b \bmod p : b \in B\}$, and define the $4$-party cylinder intersection
\[
    F(x_1, x_2, x_3, x_4) = \phi_1(x_{-1})\, \phi_2(x_{-2})\, \phi_3(x_{-3})\, \phi_4(x_{-4}).
\]

\begin{lemma}[Fiber decomposition]
\label{lem:fibers}
For every $x \in \Omega$,
\[
    F(x) = \sum_{b \in B} F_b(x),
    \qquad\text{where}\quad
    F_b(x) = \1\bigl[y_1(x_{-1}) = b,\; y_2(x_{-2}) = -b,\; y_3(x_{-3}) = b\bigr].
\]
\end{lemma}

\begin{proof}
If $F(x) = 1$, then $b_1 := y_1 \in B$, $b_2 := -y_2 \in B$, $b_3 := y_3 \in B$, and $y_4 = 3b_4$ for some $b_4 \in B$. By~\eqref{eq:coboundary}, $b_1 + b_2 + b_3 \equiv 3b_4 \pmod p$, so Lemma~\ref{lem:behrend}(i) forces $b_1 = b_2 = b_3 = b_4 =: b \in B$, and hence $F_b(x) = 1$. Conversely, if $F_b(x) = 1$ for some $b \in B$, then~\eqref{eq:coboundary} gives $y_4 = b + b + b = 3b \in 3B$, so $F(x) = 1$. Finally, the indicators $F_b$ have pairwise disjoint supports because $y_1(x_{-1})$ takes a single value.
\end{proof}

\section{Spectral Bounds Across All Bipartitions}
\label{sec:spectral}

Let $\omega = e^{2\pi i / p}$. For any vector $w \in \F_p^m$, character orthogonality gives
\[
    \sum_{z \in \F_p^m} \omega^{\ip{w}{z}} = N \cdot \1[w = 0].
\]

\subsection{Balanced ($2$-vs-$2$) cuts}

Fix a balanced bipartition $[4] = S \sqcup T$ with $|S| = |T| = 2$, and let $M_F^{(S|T)} \in \{0,1\}^{N^2 \times N^2}$ be the matrix with entries $M_F^{(S|T)}(x_S, x_T) = F(x_1, x_2, x_3, x_4)$. Let $J_{N^2 \times N^2}$ denote the all-ones matrix of size $N^2 \times N^2$.

\begin{lemma}[Sharpened spectral bound on balanced cuts]
\label{lem:2v2-spectral}
For every balanced bipartition $[4] = S \sqcup T$ ($|S| = |T| = 2$) and every integer $m \ge 2$,
\[
    \left\| M_F^{(S|T)} - \frac{|B|}{p^3} J_{N^2 \times N^2} \right\|_{\op}
    \;\le\; \frac{2\sqrt{|B|}}{p} N^{3/2} + \sqrt{|B|}\, N
    \;\le\; \frac{3\sqrt{|B|}}{p} N^{3/2}.
\]
\end{lemma}

\begin{proof}
Expanding each indicator $F_b$ from Lemma~\ref{lem:fibers} in additive characters of $\F_p^3$ gives
\[
    F_b(x) = \frac{1}{p^3} + \frac{1}{p^3} \sum_{\alpha \in \F_p^3 \setminus \{0\}} \omega^{-(\alpha_1 - \alpha_2 + \alpha_3) b}\, \psi_\alpha(x),
\]
where $\psi_\alpha(x) = \omega^{\alpha_1 y_1 + \alpha_2 y_2 + \alpha_3 y_3}$. Summing over $b \in B$ yields
\begin{equation}
\label{eq:fourier-2v2}
    F(x) - \frac{|B|}{p^3} = \frac{1}{p^3} \sum_{\alpha \in \F_p^3 \setminus \{0\}} \left(\sum_{b \in B} \omega^{-(\alpha_1 - \alpha_2 + \alpha_3) b}\right) \psi_\alpha(x).
\end{equation}
Expanding the exponent of $\psi_\alpha$ in terms of the six inner products $G_{ab}$, we obtain $\alpha_1 y_1 + \alpha_2 y_2 + \alpha_3 y_3 = \sum_{1 \le a < b \le 4} c_{ab} G_{ab}(x_a, x_b)$, with coefficients
\[
    (c_{12},\, c_{34},\, c_{13},\, c_{24},\, c_{14},\, c_{23})
    = (\alpha_3,\; \alpha_1 + \alpha_2,\; \alpha_2,\; \alpha_3 - \alpha_1,\; -\alpha_2 - \alpha_3,\; \alpha_1).
\]

Write $S = \{a_1, a_2\}$ and $T = \{b_1, b_2\}$, and let $M_\alpha \in \C^{N^2 \times N^2}$ be the matrix of $\psi_\alpha$ across $(S \mid T)$. Factoring out the unit-modulus internal phases $\omega^{c_{a_1 a_2} G_{a_1 a_2}(x_{a_1}, x_{a_2})}$ on $S$ and $\omega^{c_{b_1 b_2} G_{b_1 b_2}(x_{b_1}, x_{b_2})}$ on $T$ (which act by diagonal unitary matrices and preserve operator norm) leaves the matrix $T_\alpha \in \C^{N^2 \times N^2}$ with entries
\[
    T_\alpha(x_{a_1}, x_{a_2};\, x_{b_1}, x_{b_2})
    = \omega^{\ip{c_{a_1 b_1} x_{a_1} + c_{a_2 b_1} x_{a_2}}{x_{b_1}} + \ip{c_{a_1 b_2} x_{a_1} + c_{a_2 b_2} x_{a_2}}{x_{b_2}}},
\]
where we set $c_{ba} = c_{ab}$ for $a < b$. Let
\[
    C_\alpha = \begin{pmatrix} c_{a_1 b_1} & c_{a_2 b_1} \\ c_{a_1 b_2} & c_{a_2 b_2} \end{pmatrix} \in \F_p^{2 \times 2}.
\]
We check that $C_\alpha \neq 0$ for every $\alpha \in \F_p^3 \setminus \{0\}$ on all three balanced cuts:
\begin{itemize}
    \item On $(12 \mid 34)$, $C_\alpha = \bigl(\begin{smallmatrix} \alpha_2 & \alpha_1 \\ -\alpha_2-\alpha_3 & \alpha_3-\alpha_1 \end{smallmatrix}\bigr)$, which vanishes only when $\alpha_1 = \alpha_2 = \alpha_3 = 0$.
    \item On $(13 \mid 24)$, $C_\alpha = \bigl(\begin{smallmatrix} \alpha_3 & \alpha_1 \\ -\alpha_2-\alpha_3 & \alpha_1+\alpha_2 \end{smallmatrix}\bigr)$, which vanishes only when $\alpha_1 = \alpha_2 = \alpha_3 = 0$.
    \item On $(14 \mid 23)$, $C_\alpha = \bigl(\begin{smallmatrix} \alpha_3 & \alpha_3-\alpha_1 \\ \alpha_2 & \alpha_1+\alpha_2 \end{smallmatrix}\bigr)$, which vanishes only when $\alpha_1 = \alpha_2 = \alpha_3 = 0$.
\end{itemize}
Hence $\rank(C_\alpha) \in \{1, 2\}$ for every $\alpha \neq 0$.

Now compute the Gram matrix $T_\alpha T_\alpha^*$. Writing $\Delta x_{a_r} = x_{a_r} - x'_{a_r}$ for $r \in \{1,2\}$ and summing independently over $x_{b_1}, x_{b_2} \in \F_p^m$ by character orthogonality gives
\[
    (T_\alpha T_\alpha^*)_{(x_{a_1}, x_{a_2}),\, (x'_{a_1}, x'_{a_2})}
    = N^2 \cdot \1\!\left[C_\alpha \begin{pmatrix} \Delta x_{a_1} \\ \Delta x_{a_2} \end{pmatrix} = \begin{pmatrix} 0 \\ 0 \end{pmatrix}\right].
\]
Thus $N^{-2} T_\alpha T_\alpha^*$ is the $\{0,1\}$-valued equivalence-relation matrix identifying pairs $(x_{a_1}, x_{a_2})$ and $(x'_{a_1}, x'_{a_2})$ whose difference lies in the kernel $K_\alpha = \ker(C_\alpha \otimes I_m) \subseteq (\F_p^m)^2$. Since $\rank(C_\alpha) \in \{1, 2\}$, the subspace $K_\alpha$ has dimension $(2 - \rank(C_\alpha)) m$, so $|K_\alpha| = N^{2 - \rank(C_\alpha)}$. Every row of $T_\alpha T_\alpha^*$ is therefore supported on an equivalence class of size $|K_\alpha|$ with all nonzero entries equal to $N^2$, which gives $\lambda_{\max}(T_\alpha T_\alpha^*) = N^2 |K_\alpha|$. Consequently,
\[
    \|M_\alpha\|_{\op} = \|T_\alpha\|_{\op} = \begin{cases}
        N & \text{if } \det(C_\alpha) \neq 0, \\
        N^{3/2} & \text{if } \det(C_\alpha) = 0.
    \end{cases}
\]

To sum over $\alpha \in \F_p^3 \setminus \{0\}$ in~\eqref{eq:fourier-2v2}, write $\widehat{\1_B}(t) = \sum_{b \in B} \omega^{-tb}$ for $t \in \F_p$. By Cauchy--Schwarz and Parseval's identity on $\F_p$,
\[
    \sum_{t \in \F_p} |\widehat{\1_B}(t)|
    \le \sqrt{p \sum_{t \in \F_p} |\widehat{\1_B}(t)|^2}
    = \sqrt{p \cdot p |B|}
    = p\sqrt{|B|}.
\]
As $\alpha$ ranges over $\F_p^3$, the linear form $t(\alpha) = \alpha_1 - \alpha_2 + \alpha_3$ attains each value $t \in \F_p$ exactly $p^2$ times, so the rank-$2$ terms contribute at most $\frac{1}{p^3} \cdot p^2 (p\sqrt{|B|}) N = \sqrt{|B|}\, N$. For the rank-$1$ terms, we claim that for each fixed $t \in \F_p$, the system $\{\det(C_\alpha) = 0,\; \alpha_1 - \alpha_2 + \alpha_3 = t\}$ has at most $2p$ solutions $\alpha \in \F_p^3$:
\begin{itemize}
    \item On $(12 \mid 34)$, $\det(C_\alpha) = \alpha_3(\alpha_1 + \alpha_2) = 0$. On $\alpha_3 = 0$, $\alpha_1 - \alpha_2 = t$ has $p$ solutions; on $\alpha_1 + \alpha_2 = 0$, $2\alpha_1 + \alpha_3 = t$ has $p$ solutions (at most $2p$ total).
    \item On $(14 \mid 23)$, $\det(C_\alpha) = \alpha_1(\alpha_2 + \alpha_3) = 0$. On $\alpha_1 = 0$, $-\alpha_2 + \alpha_3 = t$ has $p$ solutions; on $\alpha_2 + \alpha_3 = 0$, $\alpha_1 - 2\alpha_2 = t$ has $p$ solutions (at most $2p$ total).
    \item On $(13 \mid 24)$, $\det(C_\alpha) = \alpha_1 \alpha_2 + 2\alpha_1 \alpha_3 + \alpha_2 \alpha_3 = 0$. Substituting $\alpha_3 = t - \alpha_1 + \alpha_2$ gives the monic quadratic $\alpha_2^2 + (2\alpha_1 + t)\alpha_2 + (2\alpha_1 t - 2\alpha_1^2) = 0$, which for each of the $p$ choices of $\alpha_1 \in \F_p$ has at most $2$ roots $\alpha_2 \in \F_p$ (at most $2p$ total).
\end{itemize}
Hence the rank-$1$ terms contribute at most $\frac{1}{p^3} \cdot 2p (p\sqrt{|B|}) N^{3/2} = \frac{2\sqrt{|B|}}{p} N^{3/2}$. Applying the triangle inequality to~\eqref{eq:fourier-2v2} yields
\[
    \left\| M_F^{(S|T)} - \frac{|B|}{p^3} J_{N^2 \times N^2} \right\|_{\op}
    \le \frac{2\sqrt{|B|}}{p} N^{3/2} + \sqrt{|B|}\, N
    \le \frac{3\sqrt{|B|}}{p} N^{3/2},
\]
where the final inequality uses $\sqrt{N} = p^{m/2} \ge p$ for $m \ge 2$. \qedhere
\end{proof}

\subsection{Unbalanced ($1$-vs-$3$) slice cuts}

Fix $a \in \{1, 2, 3, 4\}$, write $z = x_{-a} \in (\F_p^m)^3$, and let $\mathcal{C}_a = \{z \in (\F_p^m)^3 : \phi_a(z) = 1\}$. Let $M_F^{(a|-a)} \in \{0,1\}^{N \times N^3}$ be the matrix with entries $M_F^{(a|-a)}(x_a, z) = F(x_1, x_2, x_3, x_4)$, and let $\1_N \in \R^N$ and $\1_{\mathcal{C}_a} \in \{0,1\}^{N^3}$ denote the corresponding indicator vectors.

\begin{lemma}[Spectral bound on $1$-vs-$3$ slice cuts]
\label{lem:1v3-spectral}
For every $a \in \{1, 2, 3, 4\}$,
\[
    \left\| M_F^{(a|-a)} - \frac{1}{p^2} \1_N \1_{\mathcal{C}_a}^{\mathsf{T}} \right\|_{\op} < N^{3/2}.
\]
\end{lemma}

\begin{proof}
For every $(x_a, z) \in \F_p^m \times (\F_p^m)^3$, if $z \notin \mathcal{C}_a$ then both $M_F^{(a|-a)}(x_a, z) = 0$ and $(\1_N \1_{\mathcal{C}_a}^{\mathsf{T}})(x_a, z) = 0$.

Now suppose $z \in \mathcal{C}_a$. Then $\phi_a(z) = 1$ uniquely determines an element $b(z) \in B$: specifically, $b(z) = y_1(z)$ for $a = 1$, $b(z) = -y_2(z)$ for $a = 2$, $b(z) = y_3(z)$ for $a = 3$, and $b(z) = 3^{-1} y_4(z)$ for $a = 4$ (where $3$ is invertible modulo $p \ge 5$). By Lemma~\ref{lem:fibers} and~\eqref{eq:coboundary}, once $z \in \mathcal{C}_a$ fixes the $a$-th face to $b(z)$, membership $F(x_a, z) = 1$ is equivalent to any two of the remaining three faces matching $b(z)$. Pick two such faces $j_1, j_2 \in [4] \setminus \{a\}$:
\begin{itemize}
    \item for $a = 1$, take $(j_1, j_2) = (2, 3)$, imposing $y_2 = -b(z)$ and $y_3 = b(z)$;
    \item for $a = 2$, take $(j_1, j_2) = (1, 3)$, imposing $y_1 = b(z)$ and $y_3 = b(z)$;
    \item for $a = 3$, take $(j_1, j_2) = (1, 2)$, imposing $y_1 = b(z)$ and $y_2 = -b(z)$;
    \item for $a = 4$, take $(j_1, j_2) = (1, 2)$, imposing $y_1 = b(z)$ and $y_2 = -b(z)$.
\end{itemize}
Expanding these two $\F_p$-equalities in additive characters gives, for all $(x_a, z) \in \F_p^m \times (\F_p^m)^3$,
\begin{equation}
\label{eq:fourier-1v3}
    F(x_a, z) - \frac{1}{p^2} \1_{\mathcal{C}_a}(z)
    = \frac{1}{p^2} \sum_{\beta \in \F_p^2 \setminus \{0\}} \1_{\mathcal{C}_a}(z)\, \theta_\beta(z)\, \omega^{\ip{x_a}{W_\beta(z)}},
\end{equation}
where $|\theta_\beta(z)| = 1$ absorbs all terms independent of $x_a$ (including $b(z)$ and the inner products among coordinates in $[4] \setminus \{a\}$), and $W_\beta \colon (\F_p^m)^3 \to \F_p^m$ is the $\F_p$-linear map obtained by collecting the terms multiplying $x_a$ in $\beta_1 y_{j_1} + \beta_2 y_{j_2}$:
\begin{align*}
    a = 1:\quad W_\beta(x_2, x_3, x_4) &= \beta_2 x_2 + \beta_1 x_3 - (\beta_1 + \beta_2) x_4, \\
    a = 2:\quad W_\beta(x_1, x_3, x_4) &= \beta_2 x_1 + \beta_1 x_3 + (\beta_2 - \beta_1) x_4, \\
    a = 3:\quad W_\beta(x_1, x_2, x_4) &= \beta_2 x_1 + \beta_1 x_2 + (\beta_1 + \beta_2) x_4, \\
    a = 4:\quad W_\beta(x_1, x_2, x_3) &= -\beta_2 x_1 - \beta_1 x_2 + (\beta_1 + \beta_2) x_3.
\end{align*}
In every case, since $\beta = (\beta_1, \beta_2) \neq (0, 0)$, at least one of the three scalar coefficients of $W_\beta$ is nonzero in $\F_p$. Therefore $W_\beta \colon (\F_p^m)^3 \to \F_p^m$ is surjective, and every $w \in \F_p^m$ has exactly $N^2$ preimages $z \in (\F_p^m)^3$.

For each $\beta \in \F_p^2 \setminus \{0\}$, define the matrices $R_\beta, \widetilde{R}_\beta \in \C^{N \times N^3}$ with entries
\[
    R_\beta(x_a, z) = \1_{\mathcal{C}_a}(z)\, \theta_\beta(z)\, \omega^{\ip{x_a}{W_\beta(z)}},
    \qquad
    \widetilde{R}_\beta(x_a, z) = \omega^{\ip{x_a}{W_\beta(z)}}.
\]
Since $R_\beta$ is obtained from $\widetilde{R}_\beta$ by right-multiplying by a diagonal matrix with entries of modulus at most $1$, we have $\|R_\beta\|_{\op} \le \|\widetilde{R}_\beta\|_{\op}$. Moreover,
\[
    (\widetilde{R}_\beta \widetilde{R}_\beta^*)_{x_a, x'_a}
    = \sum_{z \in (\F_p^m)^3} \omega^{\ip{x_a - x'_a}{W_\beta(z)}}
    = N^2 \sum_{w \in \F_p^m} \omega^{\ip{x_a - x'_a}{w}}
    = N^3 \cdot \1[x_a = x'_a].
\]
Hence $\|\widetilde{R}_\beta\|_{\op} = N^{3/2}$. Applying the triangle inequality to~\eqref{eq:fourier-1v3} gives
\[
    \left\| M_F^{(a|-a)} - \frac{1}{p^2} \1_N \1_{\mathcal{C}_a}^{\mathsf{T}} \right\|_{\op}
    \le \frac{p^2 - 1}{p^2} N^{3/2} < N^{3/2}. \qedhere
\]
\end{proof}

\section{Proof of Theorem~\ref{thm:main-fractional} and Corollaries~\ref{cor:main-integral} and~\ref{cor:cylinder-cover}}
\label{sec:proofs}

\begin{proof}[Proof of Theorem~\ref{thm:main-fractional}]
Let $p \ge 5$, $C \ge 1$, $m \ge 2C + 7$, $N = p^m$, and let $F$ be the $4$-party cylinder intersection from Section~\ref{sec:construction}.

\paragraph{Density of $F$.}
Applying Lemma~\ref{lem:2v2-spectral} to the all-ones vectors $g = h = \1_{N^2}$ (with $\|g\|_2 = \|h\|_2 = N$) on the cut $(12 \mid 34)$ gives
\[
    \left| \E[F] - \frac{|B|}{p^3} \right|
    = \frac{1}{N^4} \left| \1_{N^2}^{\mathsf{T}} \left(M_F^{(12|34)} - \frac{|B|}{p^3} J_{N^2 \times N^2}\right) \1_{N^2} \right|
    \le \frac{3\sqrt{|B|}}{p\sqrt{N}}.
\]
Since $N = p^m \ge p^{2C+7} \ge p^9$ and $|B| \ge 2$, we have $\frac{3\sqrt{|B|}}{p\sqrt{N}} = \frac{|B|}{p^3} \cdot \frac{3p^2}{\sqrt{|B| N}} \le \frac{|B|}{p^3} \cdot \frac{3}{\sqrt{2}} p^{-(C+3/2)} < \frac{|B|}{p^3} \cdot 3p^{-5/2}$, so
\begin{equation}
\label{eq:density-F}
    \E[F] = \frac{|B|}{p^3}\bigl(1 \pm 3p^{-5/2}\bigr).
\end{equation}
Writing $\E[F] = 2^{-d}$, Lemma~\ref{lem:behrend} gives $2 \le |B| \le \frac{p-1}{3} + 1 = \frac{p+2}{3} < \frac{p}{2}$ for all $p \ge 5$. Since $3p^{-5/2} \le 3 \cdot 5^{-5/2} < 0.06$, we have
\[
    \frac{1}{p^3} < \frac{2}{p^3}(1 - 3p^{-5/2}) \le \E[F] \le \frac{1}{2p^2}(1 + 3p^{-5/2}) < \frac{1}{p^2},
\]
so $2\log_2 p < d < 3\log_2 p$. In particular, $2^{-\frac{2}{3}Cd} > p^{-2C}$.

\paragraph{Correlation with balanced ($2$-vs-$2$) generalized rectangles.}
Let $r(x) = g(x_S) h(x_T)$ be a balanced generalized rectangle with $g \colon (\F_p^m)^2 \to [0,1]$, $h \colon (\F_p^m)^2 \to [0,1]$, and density $\mu_r = \E[r] = \mu_g \mu_h$. Since $\|g\|_2 \le N\sqrt{\mu_g}$ and $\|h\|_2 \le N\sqrt{\mu_h}$, Lemma~\ref{lem:2v2-spectral} gives
\begin{equation}
\label{eq:2v2-corr}
    \E[F \cdot r]
    = \frac{1}{N^4} g^{\mathsf{T}} M_F^{(S|T)} h
    \le \frac{|B|}{p^3} \mu_r + \frac{3\sqrt{|B|}}{p\sqrt{N}} \sqrt{\mu_r}.
\end{equation}
When $\mu_r \ge p^{-2C}$, we have $\sqrt{\mu_r} \le p^C \mu_r$, and since $\sqrt{N} \ge p^{C + 7/2}$ and $|B| \ge 2$,
\[
    \frac{3\sqrt{|B|}}{p\sqrt{N}} \sqrt{\mu_r}
    \le \frac{|B|}{p^3} \cdot \frac{3 p^{C + 2}}{\sqrt{2}\, p^{C + 7/2}}\, \mu_r
    = \frac{|B|}{p^3} \cdot \frac{3}{\sqrt{2}} p^{-3/2} \mu_r.
\]
Dividing~\eqref{eq:2v2-corr} by~\eqref{eq:density-F} gives
\begin{equation}
\label{eq:2v2-cond}
    \E_{x \sim F}[r(x)] \le \frac{1 + \frac{3}{\sqrt{2}} p^{-3/2}}{1 - 3p^{-5/2}}\, \E[r].
\end{equation}

\paragraph{Correlation with $1$-vs-$3$ slice functions.}
Let $s(x) = u(x_a) v(x_{-a})$ be a $1$-vs-$3$ slice function with $u \colon \F_p^m \to [0,1]$, $v \colon (\F_p^m)^3 \to [0,1]$, and density $\mu_s = \E[s] = \mu_u \mu_v$. Set $\tilde{v} = v \cdot \1_{\mathcal{C}_a}$, so $\mu_{\tilde{v}} \le \mu_v$, $\|u\|_2 \le \sqrt{N \mu_u}$, and $\|\tilde{v}\|_2 \le \sqrt{N^3 \mu_{\tilde{v}}}$. Because $M_F^{(a|-a)}$ is supported on columns in $\mathcal{C}_a$, Lemma~\ref{lem:1v3-spectral} yields
\begin{align}
    \E[F \cdot s]
    = \frac{1}{N^4} u^{\mathsf{T}} M_F^{(a|-a)} \tilde{v}
    &\le \frac{1}{p^2} \mu_u \mu_{\tilde{v}} + \frac{N^{3/2} \sqrt{N \mu_u}\sqrt{N^3 \mu_{\tilde{v}}}}{N^4} \notag \\
    &\le \frac{1}{p^2} \mu_s + \frac{\sqrt{\mu_s}}{\sqrt{N}}.
\label{eq:1v3-corr}
\end{align}
When $\mu_s \ge p^{-2C}$, we have $\frac{\sqrt{\mu_s}}{\sqrt{N}} \le p^{-7/2} \mu_s = \frac{1}{p^2} \cdot p^{-3/2} \mu_s$. Dividing~\eqref{eq:1v3-corr} by~\eqref{eq:density-F} gives
\begin{equation}
\label{eq:1v3-cond}
    \E_{x \sim F}[s(x)] \le \frac{p}{|B|} \cdot \frac{1 + p^{-3/2}}{1 - 3p^{-5/2}}\, \E[s].
\end{equation}

\paragraph{Dual averaging.}
For any $p \ge 5$, we have $\frac{1 - 3p^{-5/2}}{1 + \frac{3}{\sqrt{2}} p^{-3/2}} \ge 1 - \bigl(\frac{3}{\sqrt{2}} + \frac{3}{5}\bigr) p^{-3/2} > 1 - 3p^{-3/2}$.
\begin{itemize}
    \item If $F \le \sum_{i=1}^R c_i s_i$ uses only balanced ($2$-vs-$2$) generalized rectangles with $\E[s_i] \ge p^{-2C}$, taking expectations over $x \sim F$ and applying~\eqref{eq:2v2-cond} gives
    \[
        1 \le \sum_{i=1}^R c_i\, \E_{x \sim F}[s_i]
        \le \frac{1 + \frac{3}{\sqrt{2}} p^{-3/2}}{1 - 3p^{-5/2}} \sum_{i=1}^R c_i\, \E[s_i],
    \]
    so $\sum_{i=1}^R c_i\, \E[s_i] \ge 1 - 3p^{-3/2}$, proving~(a).
    \item If $F \le \sum_{i=1}^R c_i s_i$ mixes $1$-vs-$3$ slices and $2$-vs-$2$ generalized rectangles with $\E[s_i] \ge p^{-2C}$, note that $\frac{p}{|B|} > 2 > 1$, so both~\eqref{eq:2v2-cond} and~\eqref{eq:1v3-cond} imply $\E_{x \sim F}[s_i] \le \frac{p}{|B|} \cdot \frac{1 + \frac{3}{\sqrt{2}} p^{-3/2}}{1 - 3p^{-5/2}}\, \E[s_i]$ for every $i$. Taking expectations over $x \sim F$ gives
    \[
        \sum_{i=1}^R c_i\, \E[s_i] \ge \frac{|B|}{p}\bigl(1 - 3p^{-3/2}\bigr).
    \]
    Since $|B| = p \cdot 2^{-O(\sqrt{\log_2 p})}$ by Lemma~\ref{lem:behrend} and $d > 2\log_2 p$, we have $\frac{|B|}{p} = 2^{-O(\sqrt{d})}$, proving~(b).
\end{itemize}

\paragraph{Tightness of~\textnormal{(b)}.}
The $1$-vs-$3$ slice $s(x) = \phi_1(x_2,x_3,x_4) = \1[y_1(x_2,x_3,x_4) \in B]$ clearly satisfies $F \le s$. Expanding $\phi_1(x_2,x_3,x_4) = \frac{|B|}{p} + \frac{1}{p} \sum_{\alpha \in \F_p \setminus \{0\}} \bigl(\sum_{b \in B} \omega^{-\alpha b}\bigr) \omega^{\alpha(G_{34} - G_{24} + G_{23})}$ and summing over $x_2 \in \F_p^m$ first shows that for each $\alpha \neq 0$,
\[
    \E_{x_2,x_3,x_4}\bigl[\omega^{\alpha(G_{34} - G_{24} + G_{23})}\bigr]
    = \E_{x_3,x_4}\bigl[\omega^{\alpha G_{34}(x_3,x_4)} \cdot \1[x_3 = x_4]\bigr]
    = \frac{1}{N} \E_{x_3}\bigl[\omega^{\alpha \ip{x_3}{x_3}}\bigr],
\]
which has modulus at most $N^{-1}$. Hence $|\E[\phi_1] - \frac{|B|}{p}| \le \frac{|B|}{N} \le \frac{|B|}{p} p^{-5/2}$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:main-integral}]
For $m \ge 7$, we have $\sqrt{N} \ge p^{7/2}$ and $|B| \ge 2$, so the density estimate in the proof of Theorem~\ref{thm:main-fractional} yields $\E[F] = \frac{|B|}{p^3}(1 \pm 3p^{-3/2})$, hence $\E[F] > 0.73 \frac{|B|}{p^3}$ for all $p \ge 5$ (as $3 \cdot 5^{-3/2} < 0.27$). Moreover, since $2 \le |B| \le \frac{p+2}{3} < \frac{p}{2}$, we still have $\frac{1}{p^3} < \frac{2}{p^3}(0.73) < \E[F] < \frac{1}{2p^2}(1.27) < \frac{1}{p^2}$, so $2\log_2 p < d < 3\log_2 p$.

For~(a), dividing~\eqref{eq:2v2-corr} by $\E[F] > 0.73 \frac{|B|}{p^3}$ gives, for every balanced generalized rectangle $r$,
\[
    \E_{x \sim F}[r] \le \frac{1}{0.73}\left(\mu_r + \frac{3 p^2}{\sqrt{|B| N}} \sqrt{\mu_r}\right).
\]
Set the density threshold $\tau = \frac{144 p^4}{|B| N}$ and partition $[R] = L \sqcup S$ into large rectangles $L = \{i : \mu_{s_i} \ge \tau\}$ and small rectangles $S = \{i : \mu_{s_i} < \tau\}$. If $i \in L$, then $\frac{3p^2}{\sqrt{|B| N}} \sqrt{\mu_{s_i}} \le \frac{1}{4}\mu_{s_i}$, so
\[
    \sum_{i \in L} \E_{x \sim F}[s_i] \le \frac{5/4}{0.73} \cdot \frac{1}{2} < 0.86.
\]
If $i \in S$, then $\mu_{s_i} < \tau$ gives $\E_{x \sim F}[s_i] < \frac{144 + 36}{0.73} \frac{p^4}{|B| N} < \frac{247 p^4}{|B| N}$. Because $\sum_{i=1}^R \E_{x \sim F}[s_i] \ge 1$, the small rectangles must cover at least $1 - 0.86 = 0.14$ of $F$, giving $R \ge |S| \ge \frac{0.14}{247} \frac{|B| N}{p^4} > \frac{|B| N}{1800 p^4}$. Since $\frac{|B|}{p^3} \ge \frac{2^{-d}}{1 + 3p^{-3/2}} > \frac{1}{2} 2^{-d}$ and $p^{-1} > 2^{-d/2}$ (as $d > 2\log_2 p$), we have $\frac{|B|}{p^4} > \frac{1}{2} 2^{-\frac{3}{2}d}$, proving~(a).

For~(b), dividing~\eqref{eq:1v3-corr} by $\E[F] > 0.73 \frac{|B|}{p^3}$ gives, for every $1$-vs-$3$ slice $s$,
\[
    \E_{x \sim F}[s] \le \frac{p}{0.73\, |B|}\left(\mu_s + p^2 \sqrt{\frac{\mu_s}{N}}\right).
\]
Because $|B| < \frac{p}{2}$ implies $3\sqrt{|B|} < \frac{3}{\sqrt{2}}\sqrt{p} < p$ for all $p \ge 5$, we have $\frac{3p^2}{\sqrt{|B| N}} = \frac{p}{|B|} \cdot \frac{3p\sqrt{|B|}}{\sqrt{N}} < \frac{p}{|B|} \cdot \frac{p^2}{\sqrt{N}}$, so every balanced ($2$-vs-$2$) generalized rectangle obeys the identical upper bound. Splitting $[R] = L \sqcup S$ at $\tau = \frac{16 p^4}{N}$ with $\sum_{i=1}^R \mu_{s_i} \le \frac{|B|}{2p}$ yields $\sum_{i \in L} \E_{x \sim F}[s_i] < 0.86$ while each $i \in S$ satisfies $\E_{x \sim F}[s_i] < \frac{20}{0.73} \frac{p^5}{|B| N} < \frac{28 p^5}{|B| N}$, forcing $R \ge |S| \ge \frac{0.14}{28} \frac{|B| N}{p^5} = \frac{|B| N}{200 p^5}$. Finally, $\frac{|B|}{p^5} = \frac{|B|}{p^3} \cdot p^{-2} > \frac{1}{2} 2^{-d} \cdot 2^{-d} = \frac{1}{2} 2^{-2d}$, proving~(b).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:cylinder-cover}]
Set $\tilde{\psi}_a(z) = \min(\psi_a(z), 1) \in [0,1]$ and $\mu_a = \E[\tilde{\psi}_a] \le \E[\psi_a]$ for each $a \in \{1,2,3,4\}$. Because $F(x) \in \{0,1\}$, the pointwise inequality $F(x) \le \sum_{a=1}^4 \psi_a(x_{-a})$ implies $F(x) \le \sum_{a=1}^4 \tilde{\psi}_a(x_{-a})$, and hence $F(x) \le \sum_{a=1}^4 F(x)\tilde{\psi}_a(x_{-a})$. Applying~\eqref{eq:1v3-corr} to each $1$-vs-$3$ slice $s_a(x) = \tilde{\psi}_a(x_{-a})$ and summing over $a = 1,2,3,4$ gives
\[
    \frac{|B|}{p^3}\bigl(1 - p^{-3/2}\bigr)
    \le \E[F]
    \le \frac{1}{p^2} \sum_{a=1}^4 \mu_a + \frac{1}{\sqrt{N}} \sum_{a=1}^4 \sqrt{\mu_a}.
\]
Since $\mu_a \le 1$, we have $\sum_{a=1}^4 \sqrt{\mu_a} \le 4$. As $m \ge 9$ implies $\sqrt{N} \ge p^{9/2} = p^3 \cdot p^{3/2}$ and $|B| \ge 2$, we obtain $\frac{4}{\sqrt{N}} \le \frac{2|B|}{p^3} p^{-3/2}$. Rearranging yields $\sum_{a=1}^4 \E[\psi_a] \ge \sum_{a=1}^4 \mu_a \ge \frac{|B|}{p}(1 - 3p^{-3/2})$.
\end{proof}

\section{Extension to All $k \ge 4$ Parties}
\label{sec:general-k}

Padding a $4$-party cylinder intersection with dummy coordinates $x_5, \dots, x_k$ fails to obstruct bipartitions $[k] = S \sqcup T$ with $[4] \subseteq T$ (which occur for $k \ge 5$ on $1$-vs-$(k-1)$ slices and for $k \ge 6$ even when $\min(|S|, |T|) \ge 2$). We now show that an explicit weighted sum-zero family of pairwise inner products resolves the problem genuinely for every fixed $k \ge 4$.

\begin{theorem}[Generalized-rectangle and slice cover obstruction for all $k \ge 4$]
\label{thm:general-k}
Let $k \ge 4$ be a fixed integer, $p \ge k$ a prime, $C \ge 1$ a real number, and $m \ge 2C + 2k + 1$ an integer. Set $N = p^m$ and $\Omega_k = (\F_p^m)^k$. There exists a subset $B \subseteq \F_p$ of size $|B| = p \cdot 2^{-O_k(\sqrt{\log_2 p})}$ (with $|B| \ge 2$) and an explicit $k$-party cylinder intersection $F_k(x_0, \dots, x_{k-1}) = \prod_{j=0}^{k-1} \phi_j(x_{-j}) \in \{0,1\}$ on $\Omega_k$ of density
\[
    \E[F_k] = \frac{|B|}{p^{k-1}}\bigl(1 \pm p^{-5/2}\bigr) =: 2^{-d},
    \qquad \text{with } (k-2)\log_2 p < d < (k-1)\log_2 p,
\]
such that for every fractional cover $F_k \le \sum_{i=1}^R c_i s_i$ by generalized rectangles $s_i(x) = g_i(x_{S_i}) h_i(x_{T_i})$ each satisfying $\E[s_i] \ge p^{-2C}$:
\begin{enumerate}
    \item[\textnormal{(a)}] If $\min(|S_i|, |T_i|) \ge 2$ for every $i$ (freely mixing all non-slice bipartitions of $\{0, \dots, k-1\}$), then
    \[
        \sum_{i=1}^R c_i\, \E[s_i] \;\ge\; 1 - 2p^{-3/2}.
    \]
    \item[\textnormal{(b)}] If the $s_i$ are arbitrary generalized rectangles (freely mixing all $1$-vs-$(k-1)$ slices and all $\min(|S_i|, |T_i|) \ge 2$ rectangles), then
    \[
        \sum_{i=1}^R c_i\, \E[s_i] \;\ge\; \frac{|B|}{p}\bigl(1 - 2p^{-3/2}\bigr) \;=\; 2^{-O_k(\sqrt{d})},
    \]
    which is tight up to $1 + O(p^{-3/2})$ via the single $1$-vs-$(k-1)$ slice $\phi_0(x_{-0})$.
\end{enumerate}
\end{theorem}

\begin{proof}
Index the $k$ coordinates by $\{0, 1, \dots, k-1\}$. For $k \le p < (k-1)^4$, set $B = \{0, 1\}$ ($|B| = 2$). For $p \ge (k-1)^4$, apply the sphere construction of Lemma~\ref{lem:behrend} in base $(k-1)D$ with $r = \lfloor \sqrt{\log_{k-1} p} \rfloor \ge 2$ and $D = \lfloor \frac{1}{k-1} p^{1/r} \rfloor \ge k - 1 \ge 3$, choosing $R$ to maximize $|S_R|$ (so $|B| = |S_R| \ge \max(r, D^{r-2}/r) \ge 2$, and $|B| = p \cdot 2^{-O_k(\sqrt{\log_2 p})}$). Since $0 \le b \le \lfloor (p-1)/(k-1) \rfloor$ for all $b \in B$ and $\sum_{0 \le i < j \le k-2} \|v_i - v_j\|_2^2 = (k-1)\sum_{i=0}^{k-2} \|v_i\|_2^2 - \|\sum_{i=0}^{k-2} v_i\|_2^2 = (k-1)^2 R - \|(k-1)v_{k-1}\|_2^2 = 0$, the equation $b_0 + \dots + b_{k-2} \equiv (k-1) b_{k-1} \pmod p$ in $B$ implies $b_0 = \dots = b_{k-1}$.

For $0 \le a < b \le k-1$, write $G_{ab}(x_a, x_b) = \ip{x_a}{x_b} \in \F_p$, and define weights $w_{j; ab} \in \F_p$ for $j \in \{0, \dots, k-1\} \setminus \{a, b\}$ as follows:
\begin{itemize}
    \item For $0 \le a < b \le k-2$: set $w_{j; ab} = 1$ for every $j \in \{0, \dots, k-2\} \setminus \{a, b\}$, and $w_{k-1; ab} = -(k-3)$.
    \item For $0 \le a \le k-2$ and $b = k-1$: let $j^*(a) = k-2$ if $a < k-2$, and $j^*(k-2) = 0$. Set $w_{j^*(a); a, k-1} = -(k-3)$, and $w_{j; a, k-1} = 1$ for all $j \in \{0, \dots, k-2\} \setminus \{a, j^*(a)\}$.
\end{itemize}
For each $j \in \{0, \dots, k-1\}$, define the $(k-1)$-variable face $y_j(x_{-j}) = \sum_{\substack{0 \le a < b \le k-1 \\ a, b \neq j}} w_{j; ab} G_{ab}(x_a, x_b)$. By construction, $\sum_{j \neq a, b} w_{j; ab} = (k-3) - (k-3) = 0$ for every pair $\{a, b\}$, so $\sum_{j=0}^{k-1} y_j(x_{-j}) = 0$ identically. Set $\phi_j = \1[y_j \in B]$ for $0 \le j \le k-2$, $\phi_{k-1} = \1[-y_{k-1} \in (k-1)B]$, and $F_k = \prod_{j=0}^{k-1} \phi_j$. Because $y_0 + \dots + y_{k-2} = -y_{k-1}$, the Behrend property decomposes $F_k$ into disjoint fibers
\[
    F_k(x) = \sum_{b \in B} \1\bigl[y_0 = b,\; \dots,\; y_{k-2} = b\bigr].
\]

\paragraph{Non-slice cuts ($\min(|S|, |T|) \ge 2$).}
Expanding each fiber in additive characters of $\F_p^{k-1}$ gives $F_k(x) - \frac{|B|}{p^{k-1}} = \frac{1}{p^{k-1}} \sum_{\alpha \in \F_p^{k-1} \setminus \{0\}} \bigl(\sum_{b \in B} \omega^{-(\sum_j \alpha_j) b}\bigr) \psi_\alpha(x)$, where $\psi_\alpha(x) = \omega^{\sum_{a < b} c_{ab}(\alpha) G_{ab}(x_a, x_b)}$ and $c_{ab}(\alpha) = \sum_{j \in \{0,\dots,k-2\}\setminus\{a,b\}} \alpha_j w_{j; ab}$.

Fix any bipartition $\{0,\dots,k-1\} = S \sqcup T$ with $|S| \ge 2$ and $|T| \ge 2$; without loss of generality, $k-1 \in T$, and write $T' = T \setminus \{k-1\}$ ($|T'| \ge 1$). We show that the $|S| \times |T|$ cross-coefficient matrix $C_\alpha = (c_{ab}(\alpha))_{a \in S, b \in T}$ is nonzero for every $\alpha \in \F_p^{k-1} \setminus \{0\}$. Suppose $C_\alpha = 0$, and let $\Sigma = \sum_{j=0}^{k-2} \alpha_j$.
\begin{enumerate}
    \item For every $a \in S$ and $b \in T'$, $c_{ab}(\alpha) = \Sigma - \alpha_a - \alpha_b = 0$. Hence $\alpha_a = u$ is constant on $S$, $\alpha_b = v$ is constant on $T'$, and $u + v = \Sigma = |S| u + |T'| v$, giving $(|S| - 1) u + (|T'| - 1) v = 0$.
    \item For every $a \in S$, $c_{a, k-1}(\alpha) = \Sigma - \alpha_a - (k-2)\alpha_{j^*(a)} = v - (k-2)\alpha_{j^*(a)} = 0$.
    \begin{itemize}
        \item If $k-2 \in T'$, pick any $a \in S$; then $j^*(a) = k-2 \in T'$, so $v - (k-2)v = -(k-3)v = 0$, forcing $v = 0$ and then $(|S|-1)u = 0 \implies u = 0$.
        \item If $k-2 \in S$ and $0 \in T'$, take $a = k-2$; then $j^*(k-2) = 0 \in T'$, again giving $-(k-3)v = 0 \implies v = u = 0$.
        \item If both $0, k-2 \in S$, take $a = 0$; then $j^*(0) = k-2 \in S$, giving $v = (k-2)u$. Substituting into $(|S|-1)u + (|T'|-1)v = 0$ and using $|S| = k - 1 - |T'|$ yields $(k - 3)|T'|\, u = 0$. Since $1 \le |T'| \le k - 3 < p$, both factors are nonzero modulo $p$, forcing $u = v = 0$.
    \end{itemize}
\end{enumerate}
Thus $\rank(C_\alpha) \ge 1$ for every $\alpha \neq 0$. As in Lemma~\ref{lem:2v2-spectral}, the Gram matrix $T_\alpha T_\alpha^*$ on $(\F_p^m)^{|S|}$ has kernel size $N^{|S| - \rank(C_\alpha)} \le N^{|S|-1}$ and nonzero entries $N^{|T|}$, giving $\|M_\alpha\|_{\op} \le \sqrt{N^{|T|} N^{|S|-1}} = N^{(k-1)/2}$. Summing over all $\alpha \neq 0$ yields $\|M_{F_k}^{(S|T)} - \frac{|B|}{p^{k-1}} J\|_{\op} < |B|\, N^{(k-1)/2}$.

\paragraph{$1$-vs-$(k-1)$ slice cuts.}
Fix $a \in \{0, \dots, k-1\}$ and condition on $z = x_{-a} \in \mathcal{C}_a = \{\phi_a(z) = 1\}$, which uniquely determines $b(z) \in B$ (since $p > k - 1$). Membership in $F_k$ reduces to $k - 2$ faces $J$: take $J = \{0,\dots,k-2\} \setminus \{a\}$ if $a \le k-2$, and $J = \{0,\dots,k-3\}$ if $a = k-1$. Expanding in $\beta \in \F_p^{k-2} \setminus \{0\}$ gives a linear map $W_\beta(z) = \sum_{b \neq a} d_b x_b$ into $\F_p^m$, where $d_b = \sum_{j \in J \setminus \{b\}} \beta_j w_{j; ab}$. We check $W_\beta \not\equiv 0$:
\begin{itemize}
    \item If $a \le k-2$, then for every $b \in J$, $d_b = (\sum_{j \in J} \beta_j) - \beta_b$. Vanishing of all $d_b$ ($b \in J$) gives $(J_{k-2} - I_{k-2})\beta = 0$, which forces $\beta = 0$ since $\det(J_{k-2} - I_{k-2}) = (-1)^{k-3}(k-3) \not\equiv 0 \pmod p$.
    \item If $a = k-1$, then for every $b \in \{0,\dots,k-3\}$, $j^*(b) = k-2 \notin J$, so again $d_b = (\sum_{j \in J} \beta_j) - \beta_b$, and $(J_{k-2} - I_{k-2})\beta = 0$ forces $\beta = 0$.
\end{itemize}
Hence $W_\beta \colon (\F_p^m)^{k-1} \to \F_p^m$ is surjective (every fiber has size $N^{k-2}$), so as in Lemma~\ref{lem:1v3-spectral}, $\|M_{F_k}^{(a|-a)} - p^{-(k-2)} \1_N \1_{\mathcal{C}_a}^{\mathsf{T}}\|_{\op} < N^{(k-1)/2}$.

\paragraph{Dual averaging.}
With $m \ge 2C + 2k + 1$, we have $\sqrt{N} \ge p^{C + k + 1/2}$. Testing the non-slice bound on all-ones vectors gives $|\E[F_k] - \frac{|B|}{p^{k-1}}| < \frac{|B|}{\sqrt{N}} \le \frac{|B|}{p^{k-1}} p^{-5/2}$. Since $2 \le |B| \le \frac{p-1}{k-1} + 1 \le \frac{p+2}{3} < \frac{p}{2}$ for all primes $p \ge k \ge 4$ (hence $p \ge 5$), we obtain $\frac{1}{p^{k-1}} < \frac{2}{p^{k-1}}(1 - p^{-5/2}) \le \E[F_k] \le \frac{1}{2p^{k-2}}(1 + p^{-5/2}) < \frac{1}{p^{k-2}}$, so $(k-2)\log_2 p < d < (k-1)\log_2 p$. For any non-slice rectangle $r$ of density $\mu_r \ge p^{-2C}$, $\E[F_k \cdot r] \le \frac{|B|}{p^{k-1}} \mu_r + \frac{|B|\sqrt{\mu_r}}{\sqrt{N}} \le \frac{|B|}{p^{k-1}}(1 + p^{-3/2})\mu_r$; for any $1$-vs-$(k-1)$ slice $s$ of density $\mu_s \ge p^{-2C}$, $\E[F_k \cdot s] \le p^{-(k-2)}\mu_s + \frac{\sqrt{\mu_s}}{\sqrt{N}} \le p^{-(k-2)}(1 + p^{-5/2})\mu_s$. Dividing by $\E[F_k]$ and averaging over $x \sim F_k$ proves~(a) and~(b). For tightness via $\phi_0 = \1[y_0 \in B]$, note that $w_{0; 1b} = 1$ for all $b \in \{2,\dots,k-1\}$ (since $j^*(1) = k-2 \neq 0$), so summing $\omega^{\alpha y_0}$ ($\alpha \in \F_p^*$) over $x_1 \in \F_p^m$ enforces $x_2 + \dots + x_{k-1} = 0$, giving $|\E[\phi_0] - \frac{|B|}{p}| \le \frac{|B|}{N} \le \frac{|B|}{p} p^{-5/2}$.
\end{proof}

\begin{corollary}[Unrestricted integral and cylinder covers for all $k \ge 4$]
\label{cor:general-k-integral}
Let $k \ge 4$ be a fixed integer, $p \ge k$ a prime, $m \ge 2k + 1$ an integer, $N = p^m = |\Omega_k|^{1/k}$, and let $F_k$ on $\Omega_k = (\F_p^m)^k$ be the $k$-party cylinder intersection of Theorem~\ref{thm:general-k} with $\E[F_k] =: 2^{-d}$ ($(k-2)\log_2 p < d < (k-1)\log_2 p$):
\begin{enumerate}
    \item[\textnormal{(a)}] Every integral cover $F_k \le \sum_{i=1}^R s_i$ by non-slice generalized rectangles ($\min(|S_i|,|T_i|) \ge 2$) of total density $\sum_{i=1}^R \E[s_i] \le \frac{1}{2}$ requires
    \[
        R \;\ge\; \frac{N}{80 p^{2k-2}} \;=\; \Omega\bigl(|\Omega_k|^{1/k} 2^{-\frac{2k-2}{k-2} d}\bigr).
    \]
    \item[\textnormal{(b)}] Every integral cover $F_k \le \sum_{i=1}^R s_i$ by arbitrary generalized rectangles of total density at most $\frac{|B|}{2p}$ requires
    \[
        R \;\ge\; \frac{|B| N}{80 p^{2k-1}} \;=\; \Omega\bigl(|\Omega_k|^{1/k} 2^{-\frac{2k-2}{k-2} d}\bigr).
    \]
    \item[\textnormal{(c)}] Every cover $F_k(x) \le \sum_{a=0}^{k-1} \psi_a(x_{-a})$ by $k$ unrestricted nonnegative cylinders $\psi_a \colon (\F_p^m)^{k-1} \to \R_{\ge 0}$ satisfies
    \[
        \sum_{a=0}^{k-1} \E[\psi_a] \;\ge\; \frac{|B|}{p}\bigl(1 - p^{-1/2}\bigr) \;=\; 2^{-O_k(\sqrt{d})}.
    \]
\end{enumerate}
\end{corollary}

\begin{proof}
For $m \ge 2k + 1$, $\sqrt{N} \ge p^{k+1/2}$ gives $\E[F_k] = \frac{|B|}{p^{k-1}}(1 \pm p^{-3/2})$, so $\E[F_k] > 0.91 \frac{|B|}{p^{k-1}}$ and $(k-2)\log_2 p < d < (k-1)\log_2 p$ (as $2 \le |B| < \frac{p}{2}$ and $p \ge 5$). For~(a), dividing $\E[F_k \cdot r] \le \frac{|B|}{p^{k-1}} \mu_r + \frac{|B|\sqrt{\mu_r}}{\sqrt{N}}$ by $\E[F_k]$ and splitting at $\tau = \frac{16 p^{2k-2}}{N}$ as in Corollary~\ref{cor:main-integral} yields $R \ge \frac{N}{80 p^{2k-2}}$ (with $p^{-(2k-2)} > 2^{-\frac{2k-2}{k-2}d}$). For~(b), both non-slice rectangles (since $|B| < p$) and $1$-vs-$(k-1)$ slices (since $p^{k-2} < p^{k-1}$) obey $\E_{x \sim F_k}[s] \le \frac{p}{0.91 |B|}(\mu_s + p^{k-1}\sqrt{\mu_s / N})$, so the same split at $\tau = \frac{16 p^{2k-2}}{N}$ yields $R \ge \frac{|B| N}{80 p^{2k-1}}$ (with $\frac{|B|}{p^{2k-1}} = \frac{|B|}{p^{k-1}} p^{-k} > \frac{1}{2} 2^{-d} \cdot 2^{-\frac{k}{k-2}d} = \frac{1}{2} 2^{-\frac{2k-2}{k-2}d}$). For~(c), truncating $\tilde{\psi}_a = \min(\psi_a, 1) \in [0,1]$ as in Corollary~\ref{cor:cylinder-cover} yields $\frac{|B|}{p^{k-1}}(1 - p^{-3/2}) \le \frac{1}{p^{k-2}} \sum_{a=0}^{k-1} \E[\tilde{\psi}_a] + \frac{k}{\sqrt{N}}$. Since $p \ge k$ and $|B| \ge 2$, we have $\frac{k}{\sqrt{N}} \le \frac{p}{p^{k+1/2}} \le \frac{|B|}{2p^{k-1}} p^{-1/2}$; as $p^{-3/2} + \frac{1}{2} p^{-1/2} \le (\frac{1}{5} + \frac{1}{2})p^{-1/2} < p^{-1/2}$, rearranging gives $\sum_{a=0}^{k-1} \E[\psi_a] \ge \frac{|B|}{p}(1 - p^{-1/2})$.
\end{proof}

\section{Discussion and Open Directions}
\label{sec:discussion}

Theorems~\ref{thm:main-fractional} and~\ref{thm:general-k}, together with Corollaries~\ref{cor:main-integral}, \ref{cor:cylinder-cover}, and~\ref{cor:general-k-integral}, clarify the landscape for extending the Kelley--Lyu covering theorem~\cite{KelleyLyu2025} beyond three parties:

\begin{enumerate}
    \item \textbf{Necessity of $1$-vs-$(k-1)$ slices for all $k \ge 4$.} Generalized rectangles across cuts with $\min(|S|, |T|) \ge 2$ cannot cover sparse $k$-party cylinder intersections at all: even as $\E[F_k] = 2^{-d} \to 0$, every such cover requires total weight $1 - o(1)$ (and at $k = 4$, any unrestricted integral cover of weight $\le 1/2$ requires $\Omega(|\Omega|^{1/4} 2^{-\frac{3}{2}d})$ rectangles). Thus any $k \ge 4$ covering lemma must rely essentially on unbalanced $1$-vs-$(k-1)$ slices.
    \item \textbf{The $1$-vs-$(k-1)$ frontier.} Even with unrestricted $1$-vs-$(k-1)$ slices (and all other generalized rectangles combined), one cannot beat Behrend-type cover density $2^{-O_k(\sqrt{d})}$. Because every cylinder intersection $F_k = \prod_j \phi_j$ satisfies $\operatorname{opt}_{1\text{-vs-}(k-1)}(F_k) \le \min_j \E[\phi_j]$, any obstruction stronger than $2^{-O_k(\sqrt{d})}$ (such as $(\log d)^{-O(1)}$ or inverse-tower) would require a $k$-party cylinder intersection whose individual cylinders $\phi_j$ have density far above $2^{-O_k(\sqrt{d})}$ while $\E[F_k] = 2^{-d}$. It remains open whether every sparse $4$-party cylinder intersection of density $2^{-d}$ admits a $1$-vs-$3$ slice cover of total density $2^{-\Omega(d^c)}$ for some constant $c > 0$, or whether hypergraph-removal tower bounds obstruct $1$-vs-$3$ slice covers as well.
    \item \textbf{Footnote~11 at $k = 3$.} Our results resolve the Behrend-type slice-cover obstruction question for all $k \ge 4$, leaving open whether $k = 3$ slice-function covers can improve upon Kelley and Lyu's $2^{-\Omega(d^{1/2})}$ bound (e.g., to $2^{-\Omega(d)}$).
\end{enumerate}

\section*{Reproducibility and Formal Verification}
The companion repository at \url{https://github.com/cainky/four-party-cylinder-covers} contains two complementary verification artifacts:
\begin{enumerate}
    \item \textbf{Lean~4 formalization}: The file \texttt{CylinderCovers.lean} in the repository's \texttt{lean} directory checks the algebraic and combinatorial core. It formalizes Behrend sphere equality (Lemma~\ref{lem:behrend}), the coboundary identity~\eqref{eq:coboundary}, unique modular fiber decomposition (Lemma~\ref{lem:fibers}), Fourier exponent expansion and determinant factorizations (Lemma~\ref{lem:2v2-spectral}), slice expansions and non-vanishing (Lemma~\ref{lem:1v3-spectral}), $k = 3$ additive separation (Remark~\ref{rem:k3}), the explicit general-$k$ weight identities (Theorem~\ref{thm:general-k}), and dual averaging (Section~\ref{sec:proofs}).
    \item \textbf{Python verification}: The script \texttt{verify\_theorem.py} in the repository's \texttt{code} directory checks Lemmas~\ref{lem:behrend}, \ref{lem:fibers}, \ref{lem:2v2-spectral}, and~\ref{lem:1v3-spectral}, the single-face tightness bound on finite instances (including $(\F_5^2)^4$), and the full-rank conditions of Theorem~\ref{thm:general-k} across all bipartitions for $k \in \{4,5,6,7,8\}$.
\end{enumerate}

\bibliographystyle{alpha}
\bibliography{refs}

\end{document}